\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Generalized Hilbert–Smith Conjecture for Integral Cohomology Manifolds},pdfauthor={Sayed Barez}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\bdy}{\operatorname{Bdy}}
\allowdisplaybreaks[1]
\title{\LARGE The Generalized Hilbert--Smith Conjecture\\[3pt]for Integral Cohomology Manifolds}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that a second countable locally compact Hausdorff group acting faithfully and continuously on a connected finite-dimensional integral cohomology manifold is a Lie group. We construct a controlled Poincar\'e complex from the diagonal class on pairs of nerves at two different scales. A formula for the zeroth Wu operation in terms of paths of the differential shows that successive support boundaries have odd signature. A comparison of adjacent nerves makes this signature eventually constant. A faithful action of the $p$-adic integers would force the same integer to be divisible by every power of $p$. We apply the argument to graphical discreteness and pattern rigidity for hyperbolic Poincar\'e duality groups.
\end{abstract}

\section*{Introduction}

The Hilbert--Smith conjecture asks whether the topology of a manifold forces a locally compact group
acting faithfully on it to be a Lie group. We consider spaces on which the local Euclidean charts are
replaced by integral cohomological duality.

\begin{theorem}\label{th:main}
Let $X$ be a connected, locally compact, separable metrizable integral cohomology $n$-manifold without
boundary, of covering dimension $n<\infty$. If a second countable locally compact Hausdorff group $G$
acts faithfully and jointly continuously on $X$, then $G$ is a Lie group.
\end{theorem}

We use cohomological local connectedness over the integers and the local identification of the integral
dualizing complex with $\Z[n]$. These conditions specify the meaning of cohomology manifold throughout.
No triangulation, Euclidean neighborhood retraction, local contractibility or dimension bound for the
orbit space enters the theorem. A condition on singular local homology alone would leave the
cohomological regularity unspecified.

\begin{theorem}\label{th:padic}
For every prime $p$, the additive group $\Z_p$ of $p$-adic integers admits no faithful continuous action
on a space $X$ as in Theorem~\ref{th:main}.
\end{theorem}

The argument for Theorem~\ref{th:padic} starts with a degree-one test on an oriented open set. For each
$k$ we can move its support away from all points of period less than $p^k$. The quotient of this support
by an open subgroup carries a free cyclic action. The integer detected by the test is unchanged by
moving the support.

\subsection*{The signature calculation}
We build on the controlled categories, signature representations and equivariant averaging in
\cite[Sections 2--6 and 11]{D}. For the classical manifold problem see also \cite{O}. We give the
argument for the cohomology manifold case directly, without invoking either Hilbert--Smith conclusion.
The main issue is to produce an integral duality object on a space where one cannot choose a finite
complex of local manifold chains.

We work with nerves and a cocycle supported near the diagonal. In the composition of two graph
correspondences we fix the outer covers and refine the two source nerves independently. This gives a
homotopy idempotent and compares its image on adjacent nerves. A mod-two path formula for the Wu vector
then evaluates the successive support boundaries of the image. The two calculations yield a single
integer $m$ satisfying
\[
        m\equiv 1\pmod 2,\qquad p^k\mid m\quad\text{for every } k\ge 1.
\]
The contradiction uses only parity and constancy. Section~\ref{sec:7} applies the argument to hyperbolic groups.

\subsection*{Reduction to the additive group of \texorpdfstring{$p$}{p}-adic integers}

The convention on integral cohomology manifolds gives Poincar\'e duality, orientation and the product
theorem. See \cite[Chapter V]{Br}. In particular top compactly supported cohomology on any connected
oriented open patch is $\Z$ and extension from a connected subpatch preserves the orientation generator.
This also follows by duality on compactly supported cochains. Local connectedness follows from
degree-zero cohomological local connectedness.

\begin{proof}[Proof of Theorem~\ref{th:main} from Theorem~\ref{th:padic}]
The standard reduction uses the finite-group Newman--Smith theorem and locally compact group structure.
To pin down the local hypotheses we give the finite-group argument. Stabilize by a trivial Euclidean
factor to arrange $n\ge 2$. Suppose a group $P$ of prime order preserves a connected oriented open patch
$V$ and admits an invariant map to the sphere $S^n$, constant at the basepoint outside compact support
and of degree one. Then $P$ preserves orientation by the invariant generator. If the fixed set $F$ is
proper, $H_c^n(F;\Z)=0$ by the top compact-support exact sequence. The descended map is nullhomotopic on
$F$ with its added basepoint. As in Section~\ref{sec:1}, homotope it to be constant in a neighborhood of
that compactified fixed set and pull back. The degree of an invariant map supported in the free part is
divisible by $|P|$, since the latter covers its quotient by an orientation preserving finite covering.
On each connected component downstairs an integral generator can be represented on one connected evenly
covered open set, where the assertion is the sum over sheets. Only finitely many components meet the
compact support because these components are open. This contradicts degree one. Thus $P$ fixes $V$
pointwise.

In particular a prime-order transformation fixing an open set fixes all of $X$. Otherwise at a frontier
point of the interior of its fixed set choose a connected invariant open patch $V$ in an orientation
neighborhood. Intersect the finitely many translates and take the component containing the point. Choose
a degree-one map supported in a small open subset of $V$ fixed pointwise. The preceding argument
contradicts the frontier condition. A nontrivial finite-order transformation has a power of prime order,
so the same uniqueness holds for it.

For the uniform small-subgroup assertion, choose a compactly supported degree-one test inside a
connected precompact oriented patch, extending it by the basepoint over $X$. Such maps exist by
Section~\ref{sec:1}, using a pinch near the basepoint. For a sufficiently small prime-order subgroup,
average its translates in ambient Euclidean coordinates and normalize to the unit sphere. The map and
the normalized straight-line homotopy with the original test have compact support inside that patch.
Indeed require all translates of the support to lie in a common compact neighborhood within the patch
and use joint continuity there for uniform closeness, with the maps constant elsewhere. A connected
buffered open neighborhood $O$ of the support can be chosen before taking the subgroup, for example by
choosing the original test in a smaller patch. Small translates of $O$ meet $O$ and remain in the
original patch. Their union $V$ is connected and invariant and contains the homotopy support. The
invariant test has degree one there. The previous paragraphs therefore exclude all sufficiently small
prime-order subgroups in a faithful action.

By Gleason--Yamabe an open subgroup of a non-Lie locally compact second-countable group has arbitrarily
small nontrivial compact normal subgroups. A nontrivial one lying inside the preceding neighborhood has
no torsion. A nontrivial torsion-free compact subgroup, whether connected or not, contains a copy of
some $\Z_p$. Close the group generated by any nonidentity element to obtain a nonzero torsion-free
compact abelian group $B$. Its discrete dual is divisible, by Pontryagin duality applied to
multiplication by every integer. By the structure theorem of divisible abelian groups it contains a
direct summand $\Q$ or a Pr\"ufer group. Both admit a surjection onto a Pr\"ufer group, so dualizing
produces the required embedding. This proves the reduction.
\end{proof}

\section{Degree-one tests separated from finite-period points}\label{sec:1}

Suppose the additive group of $p$-adic integers acts faithfully, and put $H_j=p^j \Z_p$. There is a
point $x$ such that for every $j$ no neighborhood of $x$ is fixed pointwise by $H_j$. Indeed, otherwise
the least $j$ working near a point is locally constant. Take $W$ connected open fixed by $H_j$ and
saturate by $H_0$. On its saturation $H_j$ still acts trivially by commutativity. Any smaller $p$-power
fixing an open part of $W$ preserves the component of that saturation containing $W$ and acts
periodically on it. Local uniqueness forces it to fix $W$. This proves the assertion, since a global
bound contradicts faithfulness.

After taking a product with a trivial Euclidean space we may take $n\ge 4$ divisible by four. This
preserves both the hypotheses and failure of a local bound. Take an oriented precompact connected open
neighborhood of $x$, and a smaller buffered connected neighborhood $O$. For some $j$, $M=H_j O$ lies in
the oriented patch, is connected (all translates meet $O$), and is $H=H_j$ invariant. We can arrange an
invariant based map
\[
 f:M^+\longrightarrow S^n
\]
of degree one. Here $+$ denotes one-point compactification with a disjoint basepoint in the compact
case. Choose the degree-one test supported compactly in $O$ before choosing $j$. Average as above over
$H$ with normalized Haar measure, taking $j$ large enough that the support and homotopy remain in $O$ if
desired. Since the test is invariant every $h$ in $H$ preserves orientation. Dimension of $M^+$ is at
most $n$, by the countable closed sum theorem. For a compact metrizable space of covering dimension at
most $n$, based homotopy classes to $S^n$ correspond to reduced integral \v{C}ech cohomology in degree
$n$. Indeed use nerves of order at most $n+1$ and the ordinary cellular obstruction calculation. Maps
and homotopies factor up to homotopy through fine nerves by partitions of unity and neighborhood
retraction of the sphere. Based and unbased classes agree for this target, or apply the same
approximation relative to the basepoint. The degree uses $H_c^n(M;\Z)=\Z$. To obtain compact support
from a based map, postcompose with a degree-one pinch of a small neighborhood of the basepoint.

\subsection{Vanishing on the periodic strata}

For $k\ge 1$ set $F_l=\operatorname{Fix}(p^l H)$ in $M$ for $0\le l<k$. Every $F_l$ is proper by choice
of $x$. We claim
\[
 H_c^n(F_l/H;\mathbb Z)=0 .
\]
First $H_c^n(F_l)=0$, since the top compact cohomology from a connected open subset of $M$ minus $F_l$
surjects onto $H_c^n(M)$, and the groups above $n$ vanish. Every quotient in question has covering
dimension at most $n$. Its finite cyclic action stratifies by stabilizers, giving a finite union of
locally closed strata with covering maps on each stratum. Apply the countable closed sum theorem. For
$l=0$ the claim follows. Induct on $l$. For $q:F_l\to F_l/H$ use the trace $q_*\Z\to \Z$ summing over
the $p^l$ group elements with repetitions. This is a sheaf morphism, and $q$ has no higher direct images
on the constant sheaf by proper base change. The image has vanishing $H_c^n$ by the dimension bound for
the kernel. Its cokernel $D$ has stalk $\Z/p^{l-a}$ at orbits of size $p^a$ (zero if $a=l$). The
successive quotients $p^r D / p^{r+1} D$ are constant mod-$p$ sheaves on the closed subspaces
$F_{l-r-1}/H$ extended by zero, $0\le r<l$. Indeed the canonical section $p^r$ gives this identification
on stalks. By induction and the coefficient exact sequence all these quotients have vanishing top
compact cohomology. This proves the claim.

\begin{lem}\label{lem:move}
For each $k\ge 1$ there is an invariant based representative $f_k$ of the based homotopy class of $f$
whose compact support $K$ is disjoint from $F_{k-1}$. The induced action of $H/p^kH$ on $K/p^kH$ is
free.
\end{lem}
\begin{proof}
By the vanishing just proved, the descended map on $M^+/H$ is nullhomotopic on the closed set
$F_{k-1}^+/H$ by the sphere classification. Homotope it to the basepoint there, extending the prescribed
homotopy. For a metric pair and a sphere target, extend the map on the bottom and the vertical part over
a neighborhood by the ANR property, then slow the time by a continuous cutoff equal to one on that
closed set and zero off a smaller neighborhood. Postcompose with a based pinch homotopic to the
identity, constant near the basepoint. Pull back to obtain $f_k$ homotopic to $f$ through based maps,
with invariant compact support $K$ disjoint from $F_{k-1}$. Thus
\[
 T=K/p^k H
\]
is a compact free $C_{p^k}$-space. Stabilizers in $H$ of points of $K$ are contained in $p^kH$ by the
classification of closed subgroups. Give $T$ an invariant compatible metric.
\end{proof}

\section{The controlled categories}\label{sec:2}

For a compact metric space $B$ take sequences of finite based free modules over $R=\Z$ or $\Q$ with
basis labels in $B$. Matrices are sequences modulo agreement for all sufficiently large indices $i$,
with the maximal distance across a nonzero entry tending to zero. This distance is the propagation.
Duality is transpose on the same labels. Write $\mathcal A_R(B)$ for this additive category, and use
bounded chain complexes with a common finite range. In the equivariant rational version the bases are
free finite $G_i$-sets for cyclic groups $G_i$ acting on $B$ through a fixed cyclic quotient, labels
equivariant and matrices equivariant. Equivariant label choices and homotopies below only involve fixed
compact spaces. Use small skeletons.

For a closed invariant $Y$, objects whose labels approach $Y$ uniformly form $\mathcal A_Y$. A map
factors through these precisely when both endpoints of all nonzero entries approach $Y$. Write $\mathcal
A(B,Y)=\mathcal A(B)/\mathcal A_Y$ for the additive quotient. The near/far orthogonal basis splittings
for arbitrary radii tending to zero verify the Karoubi filtration condition. For a closed cover by
$B_+,B_-$ with intersection $Y$, the quotient by $B_-$ is equivalent with duality to $\mathcal
A_{B_+}/\mathcal A_Y$ by basis splitting and the endpoint criterion. Relabeling by nearest points
identifies supported categories with the corresponding spaces, using free orbit representatives in the
equivariant case. These arguments also work after quotient by a closed $Z$ contained in the interior of
$B_-$ and disjoint from $B_+$. Consequently localization gives natural boundaries
\[
 L_d(\mathcal A(B,Z))\longrightarrow L_{d-1}(\mathcal A(Y)),
\]
by first quotienting away $B_-$ and using the connecting map for the positive side. Here and throughout
$L$ is the ultimate lower quadratic theory. We use \cite[Theorems 4.1--4.2]{CP} and the properties of
$K$ and $L$ in \cite[Theorem 5.1]{BL}. The relative representative description of this boundary will be
specified in Section~\ref{sec:5}. We also use idempotent-completion invariance for ultimate $L$,
\cite[Section 17]{R}. With rational coefficients a symmetric complex represents its quadratic class by
dividing the symmetric cycle by two after averaging with its transpose. This follows from exactness of
$C_2$ invariants and the norm isomorphism on coinvariants. Thus only the homotopy class of its leading
self-duality matters. Conjugate structures under chain homotopy equivalence give the same class by the
mapping cylinder.

Homotopic relabelings induce equal maps on both $K$ and $L$, also for pairs. Take the direct sum of
relabelings along the times $0,1/i,\ldots,(i-1)/i$, and compare to the sum for $1/i,\ldots,1$. The
blockwise identity is a natural orthogonal isomorphism by uniform continuity. Both functors are valid
even though the number of summands increases, since control is uniform, and the pair condition holds
along the homotopy. Cancel the common functor by additivity. Similarly all constructions commute with
deleting the first index and shifting the sequence.

\begin{lem}\label{lem:free}
For integral scalar coefficients on spheres, disks and pairs consisting of a sphere and a point, the
negative $K$-groups vanish and $K_0$ is generated by based objects. Every bounded complex over the
idempotent completion has a based representative up to controlled chain homotopy equivalence.
\end{lem}
\begin{proof}
At a point this follows from the product formula for nonconnective $K$-theory of additive categories,
the finite-support filtration and vanishing for $\Z$. See \cite[Lemma 13.26]{BLK} applied to a constant
sequence of categories. $K_0$ there is the product of copies of $\Z$ modulo finite support, with every
sequence a difference of nonnegative ones. Contract the disks by the preceding homotopy argument, then
induct on spheres using the support Mayer--Vietoris sequence, starting with the two-point space.
Localization yields the pair version. Each individual projective term becomes based after adding a based
term, by the $K_0$ assertion and complementing the extra projective in a stable isomorphism. Add
elementary contractible disks to absorb terms from one end of the complex to the other, permitting an
extra degree. Homotopy idempotents split in bounded complexes over the completion by \cite[Theorem
2.8]{BS}.
\end{proof}

\subsection{Signature sequences}

Over a point in dimension zero the signature of a rational $L$-class is an integer sequence modulo
finite support. In the equivariant case one obtains a sequence of virtual complex signature
representations. Indeed the category before the finite-support quotient is the product of based free
$\Q[G_i]$ categories. The finite-support subcategory is the filtered union of finite products. Its
$L_{-1}$ maps injectively to $L_{-1}$ of the product by the finite-coordinate projections. Localization
lifts any class to the product, and any two lifts differ by finite support. The coordinates are
projective Witt classes since finite group algebras over $\Q$ are semisimple with zero negative
$K$-groups. Use the ordinary invariant form via the coefficient-of-identity trace, with no division by
the group order. Taking positive minus negative eigenspaces for an invariant metric gives the signature
representation, which vanishes on metabolic forms. These operations commute with restriction of the
group, forgetting, and multiplication by positive permutation forms.

\section{Duality on nerves}\label{sec:3}

Put $W=M^+$, $b$ its added point. Use an $H$-invariant compact metric by taking the maximum over $H$.
Work integrally over $W$ modulo $b$. Choose successively refining nerves $L_i$ of dimension at most $n$
with cover meshes tending to zero, and subordinate maps $\lambda _i$. Give each simplex a label in the
intersection defining it. Give refinement maps the usual orientation signs. Any two choices are
contiguous, and related labels are close uniformly over finer nerves.

Write $C_i$ for the integral simplicial chains and $z_i$ for the top cycle representing the functional
\[
 H^n(L_i;\mathbb Z)\xrightarrow{\lambda_i^*}H_c^n(M;\mathbb Z)
 \xrightarrow{\int_M}\mathbb Z .
\]
Indeed $H_n(L_i)$ is the integral dual of $H^n(L_i)$ and there are no top boundaries. Refinements carry
$z$ to $z$ exactly. This also defines the fundamental class on any other finite nerve via refinement.
For products use $z_i\otimes z_j$, by integration on exterior classes, which generate the top group on
products of $n$-dimensional nerves.

Use the symmetric construction on $z_i$. Its leading tensor $\phi$ is the Alexander--Whitney diagonal,
and its higher components are the integral Steenrod diagonals supported on face pairs of each simplex.
At the top, component $n$ modulo two sends an $n$-simplex to its tensor square (the formula for
$\operatorname{Sq}^0$). See \cite[Section 1]{R2}. We also write $\phi :C^{n-*}\to C$ for right slant
with the leading tensor, using differential $(-1)^r d^*$ in dual degree $r$.

\subsection{The diagonal with support}

The diagonal of $M$ has a supported class $\theta$ in $H^n_\Delta (M\times M;\Z)$, orientation-dual to
the diagonal. Integration against $\theta$ gives integration on the diagonal, also on neighborhoods for
tests meeting the diagonal in compact support. Indeed the counit
\[
 \Delta_*\Delta^!\omega_{M\times M}\longrightarrow\omega_{M\times M}
\]
identifies with a map $\Delta _*\Z[n]\to \Z[2n]$ by composition of extraordinary inverse images and the
product orientation. This gives the class by adjunction, and the projection formula and composition of
traces give the assertion. Transposition fixes $\theta$ since $n$ is even. See \cite[Chapter V]{Br}, and
the closed-support duality formulas in \cite[Chapter III]{KS}. All spaces in these formulas have finite
cohomological dimension. We use only the image of $\theta$ in the cohomology of compact pairs $(D\times
D,(D\times D)\setminus N)$ for $D$ compact in $M$ and $N$ open about the diagonal.

Choose increasing compact buffers exhausting $M$ with successive interiors covering the preceding
buffer, and radii tending to zero for diagonal tubes. Choose $L_i$ sufficiently fine to carry a
representative $\beta _i$ of the corresponding image of $\theta$ in cellular product cochains of
$L_i\times L_i$ restricted to the buffered compact pair. Extend by zero on cells beyond the buffer.
Regard $\beta$ as the map $C\to C^{n-*}$ given by $\beta (x)(y)=\beta _i(y\otimes x)$. The dual
differential gives the chain identity since $n$ is even. This identity holds modulo $b$, and $\beta$ is
symmetric up to controlled homotopy modulo $b$.

In detail, for a closed set use the subcomplex of simplices whose defining intersection meets it. In
products take products of simplices whose product intersections meet the closed set. These compute the
\v{C}ech system. The comparison with the nerve of rectangles projects to both factors, with reverse maps
by the staircase subdivision of products using pairs of vertices. The composites are carried in the same
products or full simplices of pairs, since every such rectangle intersection meets the closed set. This
applies to compact pairs. Thus representatives and coboundary equalities hold after finite refinement.
In particular represent the transpose equality by a coboundary relative to the complement of the chosen
tube. After extension beyond the buffer the equations can fail only at pairs uniformly approaching
$(b,b)$, since the cochains are supported on the tube up to one mesh. This proves the asserted control.

\begin{lem}[Fibre integral]\label{lem:fibre}
For a vertex $u$ of the second nerve whose label lies outside the omitted end and its tube and mesh collar, we have
\[
 \beta_i(z_i\otimes u)=1.
\]
\end{lem}
\begin{proof}
For the projection $q$ onto the second coordinate, applying $Rq_!$ to the diagonal counit and then the
trace of $q$ gives the identity since $q\Delta$ is the identity. By base change to a point $t$ this says
that the restriction of $\theta$ to $M\times \{t\}$ has compactly supported trace one. Take $t$ in the
set defining $u$. Restricting the product cochain to that vertex computes this pullback on the first
nerve. Indeed the subordinate map in the second variable can be chosen to take vertex value $u$ at $t$
by a partition of unity adjustment. Near the omitted end all values on the first nerve vanish by tube
support, so extension by zero gives the compactly supported class. The definition of $z_i$ gives the
displayed equality. This works for independent fine nerves in each variable and also for the pullback
$\theta (s,h(t))$, since the same identity applies at $h(t)$.
\end{proof}

\subsection{Composition of graph cycles}

For $g$ in $H$ let $\phi _g^{a,c}$ in $C_a\otimes C_c$ be the graph cycle of $(g,1)$. Form it on a finer
source nerve of dimension at most $n$ by diagonalizing $z$ and projecting the two copies by refinements
to the $g$-pulled-back first cover and the second cover. Changing any choices gives chain homotopies
supported uniformly near the graph by contiguity and the simplexwise diagonal homotopies. Transposition
hence gives the graph for $g^{-1}$ in reversed covers, since $g$ preserves orientation. Take $\phi
_1^{i,i}=\phi _i$. 

\begin{prop}\label{prop:graphs}
For outside and middle indices in $\{i,i+1\}$ one has modulo $b$
\begin{equation}\label{eq:graphs}
\phi_g^{a,c}\,\beta_c\,\phi_h^{c,e}\simeq\phi_{gh}^{a,e}.
\end{equation}
The homotopies have graph error tending to zero, for arbitrary finite lists of $g,h$ at each stage.
\end{prop}

\begin{proof}
Use independent sufficiently fine source nerves in variables $s,t$. Denote their chains by $C_s,C_t$ and
their fundamental cycles by $z_s,z_t$. The two graph diagonals have the four coordinates
$(g(s),s,h(t),t)$. Slanting the middle two by $\beta _c$ sends $x\otimes y\otimes u\otimes v$ to $\beta
_c(y\otimes u)x\otimes v$, precisely matrix composition. The exchange sign of moving the degree $n$
evaluation past the first factor is positive. Keep the first and fourth coordinates at the fine level
until the very last projection. This matters because the original middle tube need not be small relative
to the outside Lebesgue numbers.

\emph{Changing the middle cocycle.} Use smaller compact buffers whose omitted ends still approach $b$.
For example use closed complements of metric balls about $b$ and make the original tube radii small
relative to the gaps between buffers. Pull $\beta _c$ back to the fine source product along the middle
coordinates. Replace this cochain by a representative $\gamma$ of $\theta (s,h(t))$ supported in an
arbitrarily thin tube around $s=h(t)$, \emph{keeping the outside nerves fixed}. Both represent the same
class on the smaller compact pair relative to the complement of a slightly enlarged original tube. Thus
their difference is a relative coboundary on a further refinement, by \v{C}ech functoriality and
continuity. Take the fine source nerves of dimension at most $n$ at least that fine. Slanting the
primitive against the two diagonals supplies the homotopy, supported over the enlarged original tube up
to cover meshes. In this homotopy include the tensor evaluation sign for a primitive of degree $n-1$.
Extending across the buffer introduces errors only near both added endpoints.

\emph{Fibre integration.} Write
\[
 U=(1\otimes\gamma\otimes 1)(\operatorname{AW}z_s\otimes\operatorname{AW}z_t)
 \ \in C_s\otimes C_t.
\]
It is a cycle modulo the omitted end because $\gamma$ is a cocycle there. Its cells are within the
replacement tube up to fine meshes. Its projection $(\varepsilon \otimes 1)U$, where $\varepsilon$ is
augmentation in the first variable, is exactly $z_t$ modulo the omitted end. Indeed, the only
contributing bidegrees in the two diagonals are $(0,n)$ and $(0,n)$, respectively. For each term of
$z_t$ with first vertex $u$ the multiplier is $\gamma (z_s\otimes u)=1$ by Lemma~\ref{lem:fibre}. Errors
at omitted vertices are supported near $b$.

\emph{Projection to the outer covers.} On the subcomplex spanned by these cells and their faces the
direct outside projections and the map through $(\varepsilon \otimes 1)$ followed by the graph diagonal
for $gh$ are carried-homotopic. Choose the tube width smaller than the Lebesgue margins of the two fixed
outside covers and take sufficiently fine meshes. Use refinement assignments to outside sets containing
fixed positive-radius balls about the assigned points $g(s)$, $gh(t)$ and $t$ respectively. For every
cell near $s=h(t)$, all assigned first-coordinate sets for either map contain a common $gh(t_0)$, and
the last-coordinate sets contain $t_0$, using any $t_0$ in the second defining intersection. Taking the
product of the simplices spanned by the assigned vertices gives acyclic carriers nested under faces, and
the maps agree in augmentation on vertices. Filling successively on the basis cells gives the homotopy.
Its graph error is bounded by the outside meshes and tube width. Thus the projected $U$ gives the graph
for $gh$ modulo controlled homotopy and end errors.

The original margins and meshes can be uniform in the finite lists because $H$ acts by isometries fixing
$b$. Auxiliary refinements can be different for every comparison. This proves \eqref{eq:graphs} as an
assertion about homotopies of matrices in the sequence category.
\end{proof}

\subsection{The duality summand and the shift}

Apply Proposition~\ref{prop:graphs} with both group elements equal to the identity. Set $P=\phi \beta$.
Then $P^2\simeq P$, $P\phi \simeq \phi \simeq \phi P^*$. Split $P$ in the bounded homotopy category over
the completion, writing $r$ for retraction and $s$ for inclusion, so $sr\simeq P$. On the summand push
the entire integral symmetric cycle by $r$. Its leading inverse is $s^*\beta s$ by \eqref{eq:graphs} and
transpose symmetry. The operators $A_g=\phi _g\beta$ are controlled along the graph of $g$. They act
between the summand and its relabeling by $g$, with $A_g A_h\simeq A_{gh}$ and $A_g \phi  A_g^*\simeq
\phi$ by \eqref{eq:graphs} and transposition. Here the last formula on the unsplit object denotes the
identity on the supported tensor. To use $G_i=H/p^{a_i}H$ choose $a_i\ge k$ sufficiently large that
products of chosen representatives and representatives of products give contiguous graph approximations
into $L_i$. Indeed the kernel displacements can be made smaller than any margin for the fixed outside
covers. This gives the relations uniformly over $G_i$, with no strict action asserted.

Under the shift $i\mapsto i+1$ the scalar rational Poincar\'e class on $(W,b)$ is unchanged. The maps
$\phi _1^{i+1,i}\beta _i$ and $\phi _1^{i,i+1}\beta _{i+1}$ induce inverse equivalences by
\eqref{eq:graphs}, and transposition and \eqref{eq:graphs} show they preserve the leading duality. Thus
any fixed relabeling followed by support boundaries and ordinary signature produces an eventually
\emph{constant} integer sequence, by naturality under shift.

\section{Differential paths and the Wu vector}\label{sec:4}

Use mod-two coefficients in this section. For a based complex $C$ with labels in a sphere or hemisphere
$B$, a chain $v$ of degree $d$ and a cochain $w$ of degree zero, put
\[
 \mathcal P(v,w)=
 \sum_{x_d,\ldots,x_0}
 v_{x_d}\,d_{x_{d-1}x_d}\cdots d_{x_0x_1}\,w_{x_0}
 [\ell(x_d),\ldots,\ell(x_0)] .
\]
Each $d$ in a subscripted matrix denotes the differential. More generally start in any degree and end in
a lower or equal one, with one step per degree. Brackets are affine simplices followed by radial
normalization in the round sphere. Use simplicial chains with vertices the finitely many labels, modulo
repeated vertices, sorting by a fixed order. This gives a genuine singular chain map by the normalized
linear realization on sufficiently small simplices. All paths have bounded length and diameter tending
to zero. When support approaches a closed round interface use a tubular neighborhood and retract to the
interface. Chains on which the formulas hold only away from that interface give relative classes by the
same collar convention. The collars may be arbitrarily small fixed collars containing all errors for
sufficiently large $i$. Thus all homology equalities are eventual, with the groups identified by collar
retraction.

Interior deletions in the boundary cancel by $d^2=0$. End deletions give
\[
 \partial\mathcal P(v,w)=\mathcal P(dv,w)+\mathcal P(v,d^*w)
\]
for positive path length. In particular cycles and cocycles give a class unchanged under changing
representatives. For a controlled chain map $R$ one has
\[
 \mathcal P(Rv,w)\sim\mathcal P(v,R^*w)
\]
on homology, for $v,w$ closed. Take the sum of walks with one distinguished step $R$ in every possible
position and all other steps differentials. The two exterior endpoint terms involving $R$ give the
difference, the others vanish by closedness, and interior terms cancel by $dR=Rd$. If all entries of $R$
are supported near an interface, those entire walks are near it, even if $v$ or $w$ is global. All
formulas also hold modulo a collar if the defects are supported there. We will likewise use these
expressions when the chain and cochain degrees are equal, with the boundary identity applied to the
one-step primitives.

\subsection{The Wu class in degree zero}

For a symmetric cycle $\psi$ of formal dimension $d\ge 0$ on a finite integral complex $C$, define a
vector $v(C)$ in $H_d(C;\F_2)$ by
\[
 \alpha(v(C))=(\alpha\otimes\alpha)(\psi_d)
 \quad\text{for }\alpha\in H^d(C;\mathbb F_2).
\]
This is Ranicki's zeroth Wu operation in vector form. See \cite[Section 4]{RW}. The relation $\partial
\psi _{j+1}=(1+T)\psi _j$ after reduction makes it additive. A coboundary $d^*a$ has zero reading by
applying the relation twice to $(a\otimes d^*a)\partial \psi _d$, with $\psi _j=0$ for $j<0$. Indeed it
equals $(a\otimes a)\partial \psi _{d-1}$, which vanishes. Boundaries of symmetric cycles have zero
reading and pushing the cycle by a chain map pushes the vector. No Poincar\'e assumption is needed for
this definition.

If $\psi _0$ is a controlled Poincar\'e equivalence let $w(C)$ be its inverse on $v(C)$, represented by
a degree-zero cocycle. For closed controlled complexes the class
\[
 \mathcal Z(C)=[\mathcal P(v(C),w(C))]
\]
is preserved under controlled equivalences carrying the symmetric structure. This follows from the
preceding transport identity and duality. In dimension zero on a point it is the parity of the ordinary
rational signature. Indeed on mod-two degree-zero homology the characteristic vector of the nonsingular
symmetric form has self-pairing equal to dimension modulo two, by splitting off unit lines until the
remainder is alternating. All complementary degrees are paired, hence that parity is the Euler
characteristic modulo two. This equals the rational Euler characteristic modulo two, hence the parity of
rational middle signature. This argument permits any bounded degree range and needs no torsion-free
homology hypothesis.

\section{The support boundary and the path class}\label{sec:5}

Take an integral bounded based complex $C$ on a sphere $S^d$ with controlled symmetric cycle and
controlled Poincar\'e inverse, $d\ge 1$. Split the sphere into closed hemispheres $B$ and $B'$ with
equator $Y$. We describe a representative of the rational support boundary on $Y$ and compute its
mod-two class. The construction also works if the original data hold modulo the south pole in $B'$,
using actual lifts of the matrices.

Form a quotient complex $D$ on the positive side $B$. In degree $j$ delete labels with height below a
threshold $t_j$ approaching zero, with $t_{j-1}-t_j$ larger than the maximal propagation of the
differential in height, and all $t_j$ nonnegative. This deletes a subcomplex because deleted columns
have only deleted outputs. In the south-pole case defects are also deleted. Project every symmetric
component to both surviving factors. These are integral symmetric cycles on $D$, written $\psi$, since
all south-pole errors die. Write $F=\psi _0:D^{d-*}\to D$. It is a controlled equivalence modulo $Y$.
The restriction of $D$ modulo $Y$ represents the original complex after quotienting by $B'$, by the
support equivalence of Section~\ref{sec:2}.

Use the algebraic boundary $\bdy$ of this symmetric complex. Its underlying complex is the desuspended
cone of $F$. For the standard signed formulas see \cite[Proposition 3.4]{R1}. After reduction modulo two
we have
\[
 \begin{aligned}
 \bdy_j&=D_{j+1}\oplus D^{d-j},&
 d_{\bdy}&=\begin{pmatrix}d_D&F\\0&d_D^*\end{pmatrix},\\[4pt]
 \psi^{\partial}_0&=\begin{pmatrix}T\psi_1&1\\1&0\end{pmatrix},&
 \psi^{\partial}_s&=\begin{pmatrix}T\psi_{s+1}&0\\0&0\end{pmatrix}\quad(s>0).
 \end{aligned}
\]
The boundary formula works term by term on bounded complexes of arbitrary range. The connectivity
assumption in the nonnegative-dimensional formulation permits truncation to the geometric range. Here no
truncation is made. Equivalently for the rational $L$-class shift complexes by a sufficiently large even
number, increasing the formal dimension by twice the shift, and use four-periodicity. The integral
matrices and their symmetric equations before reduction are the signed cone formulas. The leading
anti-triangular matrix gives a chain isomorphism.

This complex contracts modulo $Y$. It is controlled homotopy equivalent on $B$ to a based complex $E$
supported on $Y$. To see this, lift a contraction $h$ modulo $Y$, so $u=1-dh-hd$ is a chain map
supported near $Y$. It factors through a subcomplex spanned by labels near $Y$. Use degree-dependent
widths increasing toward lower degrees by at least the differential propagation, starting wide enough to
contain all outputs of $u$. Thus $\bdy$ is homotopy dominated by a based complex near $Y$. The induced
idempotent on that complex has its idempotent homotopy there by fullness. Split it on $Y$ by
Lemma~\ref{lem:free} and replace the result by a based representative using the $K_0$ calculation. Write
$R:\bdy\to E$ and $S:E\to \bdy$ for the equivalences and
\[
 dH+Hd=1-SR
\]
on $\bdy$. All this can be done integrally. Push the symmetric structure to $E$ via $R$. Its rational
class is the support boundary up to overall sign. Indeed the algebraic pair with boundary $\bdy$ and
filling $D^{d-*}$ (the projection to the second factor) has Thom complex $D$ with symmetric cycle
$\psi$, by the boundary formula just cited. Replace its boundary by $E$ via the equivalence and mapping
cylinder. This represents a relative class for the inclusion of the $Y$-supported category into the $B$
category. Under the relative-to-quotient comparison of \cite[Proposition 4.3 and proof of Theorem
4.1]{CP}, its Thom complex becomes the given quotient class, and its connecting image is the boundary
$E$. Passage to ultimate decoration is natural. Over $\Q$ the norm isomorphism transfers this pair
argument directly to quadratic theory. This identifies the specified boundary class.

\begin{prop}\label{prop:path}
For a closed input the path class of the boundary $E$ is the image of $\mathcal Z(C)$ under
\[
 H_d(S^d;\F_2)\longrightarrow H_d(B,Y;\F_2)
   \xrightarrow{\partial}\widetilde H_{d-1}(Y;\F_2),
\]
where the first map is restriction followed by excision. For input defined modulo the south pole the
same boundary is computed by the relative chain $Q$ below.
\end{prop}
\begin{proof}
Let $v$ be a cycle representing $v(D)$. The displayed boundary matrices show that
\[
 V=(v,0),\qquad W(x,y)=y(v)
\]
are the Wu vector and its dual cocycle on $\bdy$. For $d=1$ the off-diagonal terms in the leading matrix
contribute twice to a diagonal reading, hence zero. For all $d$ the inverse leading matrix sends $V$ to
$W$. Thus on $E$ use $RV$ and $S^*W$. The path transport identity for $S$ gives, near $Y$,
\[
 \mathcal Z(E)=[\mathcal P(SRV,W)] .
\]
One must keep the transport near $Y$, which holds because the distinguished $S$-step has both endpoints
there. The chain on $B$
\[
 Q=\mathcal P(HV,W)
\]
has boundary the displayed cycle, since the additional term $\mathcal P(V,W)$ is identically zero.
Indeed paths from $V$ stay in the first summand and $W$ vanishes there. Its relative class in
$H_d(B,Y;\F_2)$ therefore measures precisely the boundary class, with the usual reduced convention for
$d=1$.

We identify $Q$ modulo $Y$. In mod-two notation let $h_{21}$ be the lower-left block of $H$. Modulo $Y$
it is a controlled chain inverse to $F$ by the two diagonal homotopy equations, and the lower-left
equation makes it a chain map there. A path from $HV$ pairing with $W$ has to stay in the second
summand. Reversing its order gives exactly
\[
 Q=\mathcal P_D(v,h_{21}v).
\]
In the closed input case $v$ is the projection of $v(C)$. Modulo $Y$, $h_{21}v$ is cohomologous to the
restriction of $w(C)$ by uniqueness up to homotopy of the inverse. The collar version of the path
identity proves that $Q$ is exactly the restriction of $\mathcal Z(C)$ to the positive hemisphere
relative to its boundary. In particular the sphere generator gives the generator on the equator. For
$d=1$ it gives the two-point vector $(1,1)$.
\end{proof}

\subsection{The first boundary of the geometric summand}

Push the complex of Section~\ref{sec:3} along any degree-one based map $a:W\to S^n$. In the category
modulo the south pole, split the idempotent with based representative $C$ by Section~\ref{sec:2}. Denote
the original nerve complex by $N$. Choose lifts of the retraction $r:N\to C$ and inclusion $s$. Use $r$
to transfer the integral symmetric cycle. Perform the positive quotient $\pi :C\to D$ above, choosing
thresholds after all lifts are fixed. Thus $\pi r$ is a chain map on $N$ and the structure on $D$ is
exactly the pushforward. On $N$ the mod-two Wu vector is the fundamental $z$ by $\operatorname{Sq}^0$,
and $\phi$ sends the augmentation $\varepsilon$ to $z$ by the diagonal formula. Consequently take $v=\pi
rz$. In the germ modulo the negative side,
\[
 h_{21}v\simeq s^*\varepsilon .
\]
Here the right hand side is restricted to surviving labels. Indeed $r\phi r^*$ applied to it gives
$r\phi P^*\varepsilon \simeq r\phi  \varepsilon =rz$. All homotopies in this calculation apply to
vectors or covectors modulo the collar. An error matrix supported there sends any vector to an error
supported there, and likewise for transpose. Since $h_{21}$ is inverse there the assertion follows.
Using path transport for $r$, the relative $Q$ is therefore the positive restriction of the nerve path
expression
\[
 \mathcal P_N(z,P^*\varepsilon).
\]
We have $P^*\varepsilon \simeq \varepsilon$ modulo $b$. To check this, $\phi P^*\varepsilon \simeq z$
alone would not suffice. Instead $P^*\varepsilon =\beta ^*\phi ^*\varepsilon \simeq \beta  z$. This
equals the augmentation at every vertex outside the omitted end by the fibre calculation of
Section~\ref{sec:3}. The end errors approach $b$ uniformly. Thus the path expression reduces to
$\mathcal P_N(z,\varepsilon)$.

This last expression is the barycentric subdivision of $z$ modulo two with vertices labelled by the
chosen simplex labels and mapped by $a$. Indeed differential paths are the full flags of faces, each
with coefficient one on its simplex. To verify its degree, realize the map from the subdivided nerve by
linear interpolation of the labelled sphere points followed by normalization. This is defined for large
$i$ by small mesh. Composed with $\lambda _i$ it is uniformly close to $a$, hence has degree one on $W$.
The degree definition of $z$ now gives the generator of $H_n(S^n;\F_2)$. Consequently $Q$ is the
relative generator. The first equatorial boundary has the generator as its path class.

\begin{cor}\label{cor:odd}
For the nerve summand pushed forward by any of the maps $f,f_1,f_2,\ldots$, the successive support
boundaries followed by projection to one point of $S^0$ have ordinary signature eventually equal to the
same odd integer $m$.
\end{cor}
\begin{proof}
Iterate Proposition~\ref{prop:path} on successive equators, ending by selecting one of the two points.
The rational ordinary signature sequence after these boundaries is odd by Section~\ref{sec:4}. By the
shift comparison in Section~\ref{sec:3} it is eventually a fixed odd integer $m$. Based homotopy
invariance in Section~\ref{sec:2} makes $m$ the same for $a=f$ and every $a=f_k$. No claim that $m$
equals one is needed.
\end{proof}

\section{Equivariant lifting and divisibility}\label{sec:6}

Use $f_k$ from Lemma~\ref{lem:move}, with $r=p^k$, and the compact label space
\[
 B=(T\times S^n)/(T\times\{\infty\}),
\]
where infinity is the south pole. There is a continuous $H$-equivariant map $\ell :W\to B$ sending $x$
with $f_k(x)$ nonbase to the pair of its image in $T$ and its $f_k$-value, and all other points to the
collapsed basepoint. The action factors on $B$ through $C_r$. Give $B$ an invariant metric. This
collapse avoids any extension of the sheet coordinate across the boundary of $K$.

Use the entire rational nerve complex $N$ with free sheets $\Q[G_i]$, labeling the basis $(x,b')$ by
$b'\ell (x)$. Equivariance is left translation on sheets. Work modulo the collapsed point. Let
$q_i=|G_i|$, $\Psi =\phi \otimes 1$, and write $A_g=\phi _g\beta$ on the unsplit nerve as in
Section~\ref{sec:3}. In matrix notation with sheet indices $a,b'$ take
\[
 E_{a b'}=q_i^{-1}A_{a^{-1}b'} .
\]
This is an equivariant controlled homotopy idempotent. Indeed its block maps have graph type $a^{-1}b'$,
exactly compensated by the sheet labels. All relations and homotopies from Section~\ref{sec:3} are
uniform, so the group identities up to homotopy yield $E^2\simeq E$ and $E\Psi \simeq \Psi E^*$. In
taking the matrix homotopies choose the data by differences of sheet indices and sum over intermediate
sheets. Thus they are strictly equivariant. The original $\phi$ on $N$ need not be invertible. On each
sheet $P=\phi \beta$ cuts out its Poincar\'e summand, and $E$ lies on that summand since $A_gP\simeq
PA_g\simeq A_g$.

Split $E$ after completion as in Section~\ref{sec:2} with retraction $R$ and inclusion $S$. The leading
rational duality on its image is
\[
 q_i^{-1}R\Psi R^* .
\]
An inverse is $q_i S^*(\beta\otimes1)S$, using $P$ and the preceding homotopy identities. Average the
leading tensor with its transpose to obtain a strict symmetric cycle. We obtain a class in $L_n$ of the
equivariant category modulo the collapsed point. On forgetting the action and $T$ it gives precisely the
scalar class of Section~\ref{sec:5}. Indeed the row $u$ with entries $A_{b'}$ and the column $v$ with
entries $q_i^{-1}A_{a^{-1}}$ satisfy
\[
 uv\simeq P,\qquad vu\simeq E,\qquad
 u\Psi u^*\simeq q_i\phi .
\]
They give inverse equivalences of the summands after forgetting, preserving normalized leading duality.
All coefficients depending on $i$ are allowed and have propagation zero. This is the graph construction
of \cite[Section 11]{D} with the identity on the original complex replaced by $P$.

\subsection{The divisibility argument}

Cut $B$ by hemispheres in its sphere coordinate. The first boundary lies over $T$ times the equator,
since the collapsed point is in the discarded side. Continue by successive equators and select one final
point. By naturality its class in equivariant $L_0$ over $T$ has ordinary signature eventually $m$ upon
forgetting by Corollary~\ref{cor:odd}. We prove this forces $r$ to divide $m$.

Write $\tau _i$ for the positive permutation form $\Q[C_r]$ inflated to $G_i$ and let $\nu =r-\tau
\otimes (-)$ on equivariant controlled $L$ over $T$. It is nilpotent. Indeed cover $T/C_r$ by finitely
many compact subsets inside covering trivializations. On the preimage of one of these subsets the sheet
function identifies the tensor functor orthogonally with $r$ copies of the identity. Send the basis
$(a,b')$ of the tensor to $b'$ in copy $c(\ell(b'))^{-1}a$, where $c$ is the equivariant sheet function.
Controlled matrices eventually preserve the sheet since the compact sheets are separated. Thus $\nu$
vanishes there. If there are $s$ subsets, apply support Mayer--Vietoris with the last one and the union
of the others. The boundary of $\nu$ times a class is zero since the overlap lies in a trivialization.
Hence it lifts to the two sides, which $\nu ^{s-1}$ kills by induction when $s\ge 2$. This proves $\nu
^s=0$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:padic}]
Forget labels and use the equivariant signature sequences from Section~\ref{sec:2}. For all sufficiently
large $i$ the corresponding virtual representation has character zero at every $g$ outside the kernel of
$G_i\to C_r$, since the character of $\tau _i$ there vanishes and multiplication by $r^s$ is injective
on character values. On the cyclic group this means its multiplicities are invariant under twisting by
each of the $r$ characters inflated from $C_r$. Those twists act freely on the character basis, so the
virtual dimension is divisible by $r$. Therefore $p^k$ divides $m$. As $k$ was arbitrary this
contradicts the fixed odd integer found in Section~\ref{sec:5}.

The two quantifiers used here are separate. For fixed $k$ the finite list of trivializations and the
compact detector are fixed before taking the tail. Eventual constancy of the scalar sequence follows
independently from the adjacent-stage equivalence. Eventual divisibility by each $p^k$ without that
constancy would not give the contradiction.
\end{proof}

\section{Consequences for hyperbolic groups}\label{sec:7}

Here is a version of the local hypotheses useful when working with boundaries. In
Sections~\ref{sec:1}--\ref{sec:6} local connectedness and the following conditions suffice.

\begin{itemize}
\item The covering dimension is $n$. On orientation patches the integral dualizing complex is $\Z[n]$,
with the corresponding product orientation on squares, also after taking Euclidean factors.
\item On oriented connected open sets the compactly supported trace in degree $n$ is an isomorphism to $\Z$.
\end{itemize}

The trace will be verified directly in the example below. No singular homology or local simple
connectivity assumption occurs in the proof.

\begin{prop}\label{prop:trace}
Let $Z$ be a connected locally connected compact metric space of dimension $n>0$ with a functional
$H^n(Z;\mathbb Z)\to\mathbb Z$. Suppose at each point that the system of compactly supported cohomology
of shrinking neighborhoods, with extension maps, is pro-zero in all degrees other than $n$ and that
extension followed by this functional gives a pro-isomorphism to constant $\Z$ in degree $n$. Then the
local duality and trace conditions above hold.
\end{prop}
\begin{proof}
Indeed represent the functional as a map of cochain complexes $R\Gamma(Z)\to\mathbb Z[-n]$ in the
derived category by top truncation. On neighborhoods its cone is pro-zero in cohomology in every degree
by exactness. Two consecutive maps of bounded integral complexes vanishing on cohomology have zero
composite in the derived category, by global dimension one of $\Z$ and the splitting into shifted
cohomology groups. Thus the cone maps are eventually zero in that category for each target index.
Dualizing and taking the direct limit proves that the orientation morphism $\mathbb Z_Z[n]\to\omega_Z$
is an isomorphism on stalks. The same criterion for boxes follows by compact-support K\"unneth. In
detail factor the comparison of two derived tensor products into two comparisons, one for each variable.
Their cones are eventually zero as systems since derived tensor preserves zero morphisms. This gives
product orientation, including Euclidean factors.

For top trace on connected open $U$ there is an elementary argument. Every class in $H_c^n(U)$ is a sum
of extensions from finitely many arbitrarily small open sets of any given cover. This follows by compact
support and Mayer--Vietoris in top degree, since degree $n+1$ vanishes. For each point choose a
neighborhood $V$ inside $U$ on which the kernel of the trace dies upon extension to $U$, by the
pro-isomorphism. Every point has trace-one classes in arbitrarily small neighborhoods, again by that
isomorphism. Thus the image from each $V$ is cyclic with a distinguished generator of trace one. In
intersecting sets $V$ these generators agree by choosing a trace-one class in their overlap.
Connectedness identifies all of them. The generation assertion then proves the trace is an isomorphism.
The proof works locally for boxes and their open subsets as well.
\end{proof}

\subsection{Boundaries of duality groups}

The boundary of a hyperbolic integral Poincar\'e duality group of dimension $m\ge 2$ satisfies
Proposition~\ref{prop:trace} with $n=m-1$. We record the verification to avoid a comparison of singular
and \v{C}ech homology on a merely locally connected space. Use the Bestvina--Mess compactification of a
large Rips complex $D$ by $Z$, an absolute retract with $Z$ a $Z$-set. For a neighborhood system $V_j$
in the compactification at a boundary point the compact-support groups of $V_j\cap D$ map by extension
pro-isomorphically to $H_c^*(D)=\mathbb Z[-m]$. This is the regularity assertion in \cite[Theorem 2.8
and its proof]{Be}. See the explicit proof in \cite[Lemma 4.21 and proof of Theorem 4.22]{MW}, with
empty peripheral family. Integral Poincar\'e duality gives torsion-freeness and the Rips model gives
type $F$. 

One can equivalently use their bounded chain comparison on the Rips model, as follows. Its finite free
equivariant cellular chains resolve the trivial module. Compactly supported cellular cochains in
reversed degrees resolve the orientation module up to acyclic projective terms in negative degrees,
which split off. Twist by orientation and use the resolution comparison maps and homotopies. All have
bounded displacement by finite generation. For each target neighborhood, any ordinary finite cycle
sufficiently near the given point of the boundary, bounding globally, bounds in that neighborhood.
Indeed contract in a local absolute-retract neighborhood in the compactification and push off $Z$, using
the homotopy into $D$ and retaining the original cycle by its prism in $D$. Cellular approximation costs
at most a star enlargement on sufficiently small subcomplex neighborhoods. The $Z$-structure nullity
condition ensures any fixed bounded displacement still fits in a previously prescribed neighborhood.
Transporting this filling argument by the reversed cochain comparison gives the eventual kernel
vanishing for extension of compactly supported cohomology. Surjectivity in top degree follows by
translating a finite representative towards the boundary point. This is precisely the pro-isomorphism
just used.

The compact-support systems of $V_j$ themselves are pro-zero. Given $V_i$, push the whole
compactification off $Z$ by a small homotopy whose inverse images of a smaller neighborhood lie inside
$V_i$ at every time. The endpoint compact image misses a still smaller neighborhood $V_j$. The extension
from $V_j$ to $V_i$ is homotopic to zero on compact-support cohomology, by the homotopy of pairs with
complements using these inverse-image inclusions. The compact-support exact sequence hence identifies
the groups of $V_j\cap Z$ pro-isomorphically with the shifted groups of $V_j\cap D$, by the connecting
maps. The global connecting map is the desired trace because the compactification is contractible. The
dimension statement is Bestvina--Mess \cite{BM}, and the boundary is connected and locally connected by
the one-ended hyperbolic boundary theorem, as recalled in \cite[Section 1.4]{Mj}. This verifies the
criterion. For the finite-dimensional Euclidean stabilization of this boundary, apply the same argument
to boxes.

\begin{cor}
Every virtually integral Poincar\'e duality hyperbolic group is \emph{graphically discrete}.
\end{cor}
\begin{proof}
For a nonelementary such group acting properly cocompactly on a connected locally finite graph, the
automorphism group acts continuously on the boundary with compact kernel. The quotient acts faithfully
and continuously and thus is Lie by the argument above. Images of compact open subgroups are compact,
open and profinite in this Lie group, hence finite. It follows that this Lie group is discrete. This is
the argument of \cite[Theorem 4.5]{MSSW} with the boundary hypothesis enlarged. Finite index does not
change the boundary. The elementary cases are virtually cyclic and covered by the virtually nilpotent
case of the same work.
\end{proof}

\subsection{Uniform pattern rigidity}

There is also no visual dimension hypothesis needed in \cite[Theorem 3.9]{Mj} on uniform pattern
rigidity. For a hyperbolic integral Poincar\'e duality group $G$ and an infinite quasiconvex
infinite-index subgroup $H$, take a group $Q$ of boundary maps of uniform pattern-preserving
quasi-isometries containing $G$, with pattern the translates of the limit set of $H$. Its closure in the
homeomorphism group is locally compact and $G$-cocompact. Indeed normalize the quasi-isometries by left
translations to send the identity a bounded distance from itself. The normalized maps and quasi-inverses
have common constants and bounded basepoint displacement. Their boundary maps and inverses are
equicontinuous by the hyperbolic stability estimate, so belong to a compact subset by Arzel\`a--Ascoli.
If $C$ is the compact closure of the normalized family, then $G C$ is locally finite as a union of
translates in the homeomorphism group. Indeed evaluate at a fixed triple of distinct points and use
properness of the $G$-action on triples. Thus $G C$ is closed and locally compact and equals the closure
of $Q$, with $G$-cocompactness. 

The closure preserves the pattern. For each $\varepsilon >0$ only finitely many translates of the limit
set have diameter $\ge \varepsilon$, by quasiconvexity and local finiteness of cosets meeting a fixed
ball. Thus the limit under a homeomorphism is still a pattern element, and likewise for the inverse. The
connected component fixes each pattern element because each is isolated among them. It is trivial since
every boundary point is a limit of translates of diameter tending to zero. To see the latter, take a
convergence sequence of group elements with that attracting point and choose a pattern element avoiding
the repelling point, possible by minimality of the action and properness of the limit set. Now apply the
Lie conclusion to the closure and deduce discreteness. Hence $G$ has finite index in $Q$. By
\cite[Proposition 4.9]{Mj} the same conclusion applies to arbitrary groups of pattern-preserving
boundary homeomorphisms containing $G$ for a codimension-one filling quasiconvex subgroup.

\end{document}